\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={Lower Bounds for Dirichlet Eigenvalues by Transverse Fourier Multipliers}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\suppfile}[2]{#2}
\begin{document}
\title[Dirichlet eigenvalues and transverse multipliers]{Lower Bounds for Dirichlet Eigenvalues by Transverse Fourier Multipliers}
\author{Luca Blanchi}
\date{December 18, 2026}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
For every open set $\Omega$ of finite positive area in the plane, we prove that its Dirichlet eigenvalues satisfy $\lambda_k(\Omega)\ge 0.9522395\cdot 4\pi k/|\Omega|$ for all $k\ge1$. We count eigenvalues by following the transverse Fourier coefficients of a function along one coordinate. The positive part of a quadratic multiplier gives the coefficient $\pi/(2\sqrt{3})$ in the plane and an explicit bound in every dimension. The larger planar coefficient comes from a computer-assisted estimate on each transverse section. Using the sine modes of an enclosing rectangle, we prove the strict Pólya inequality for a rectangle with finitely many disjoint interior rectangular holes parallel to its sides whose widths sum to at most $1/30$ of its width.
\end{abstract}
\maketitle

\section{Introduction}

Let $\Omega\subset\mathbb R^d$ be open, with $0<|\Omega|<\infty$ and $d\ge2$. Write $\lambda_k$ for its Dirichlet eigenvalues in increasing order, with multiplicity, and $\omega_d$ for the volume of the unit ball. Pólya's conjecture \cite{polya} asserts that
\[
 \lambda_k\ge \Lambda_k,\qquad
 \Lambda_k=(2\pi)^2\left(\frac{k}{\omega_d|\Omega|}\right)^{2/d}.
\]
How large a fraction of $\Lambda_k$ can one obtain uniformly in both $k$ and $\Omega$? The sum estimate of Li and Yau \cite{ly} gives $d/(d+2)$. In the plane Speciel \cite{speciel} obtained $2/3$ by a trace identity. Wang and Xie \cite{wx} and Uyar \cite{uyar} developed Fourier estimates for individual eigenvalues. Our earlier use of Fourier data at two spectral cutoffs \cite[Theorem 1]{previous} gave $0.76451947$ in the plane. Here a single cutoff suffices to obtain $\pi/(2\sqrt3)$ analytically and $0.9522395$ with a computer-assisted estimate.

We separate one coordinate $x$ and take Fourier transforms in the remaining variables. For a function in the spectral subspace of eigenvalues at most one, the squared $L^2$ norm of its $x$-derivative is bounded by the integral of
\[
 Q(v)=\|v\|_2^2-\|\nabla v\|_2^2
\]
over the transverse sections, with $v$ the restriction of the function to a section. The key is to bound $Q(v)$ on each section $S$ by the squared norm of a convolution, measuring its output only on $S$. This restriction is what gives the volume in the final bound.

Indeed, after a finite Fourier approximation the transverse coefficients form a path of vectors. Up to an arbitrarily small approximation error, the same matrix controls the derivative of the path and the transverse energy deficit. Its trace is the measure of the section times the value of the convolution kernel at zero. A count of eigenphase crossings bounds the number of eigenvalues by the integral of this trace divided by $\pi$. Thus one can improve the bound simply by decreasing the integral of the Fourier multiplier, provided the section inequality still holds.

The phase count in Section~\ref{counting} is related to the unitary transport of Tang and Wang \cite{tw} for simply connected planar domains. Their evolution involves the Dirichlet-to-Neumann map. The evolution here acts on transverse coefficients and requires no regularity or connectivity of the sections.

Our first choice of multiplier is the positive part of a quadratic polynomial.

\begin{theorem}\label{analytic}
For every $k\ge1$,
\[
 \lambda_k\ge R_d^{2/d}\Lambda_k,\qquad
 R_d=\frac{(d+1)\omega_d}{2\sqrt d\,\omega_{d-1}}
       \left(\frac d{d+1}\right)^{(d+1)/2}.
\]
In particular the coefficient is $\pi/(2\sqrt3)=0.906899\ldots$ in dimension two and $(\sqrt3/2)^{2/3}$ in dimension three.
\end{theorem}

The coefficient in Theorem~\ref{analytic} exceeds $d/(d+1)$. Indeed log convexity gives $\Gamma(x+1/2)\le\sqrt{x}\,\Gamma(x)$ at $x=(d+1)/2$, whence $R_d\ge\sqrt{\pi/2}\,(d/(d+1))^{d/2}$. Stirling's formula gives
\[
 R_d^{2/d}=1-\frac{1+\log(2/\pi)}d+O(d^{-2}).
\]

The proof in Section~\ref{mult} uses only that $v$ vanishes outside $S$. Testing the values of $v$, its derivative and its convolution at several points simultaneously gives the following improvement.

\begin{theorem}\label{finite}
The following coefficients $C_d$ satisfy $\lambda_k\ge C_d\Lambda_k$ for every $k\ge1$.
\[
\begin{array}{cc|cc|cc}
 d&C_d&d&C_d&d&C_d\\ \hline
 2&0.9522395&5&0.9298730&8&0.9474543\\
 3&0.9224807&6&0.9363484&9&0.9518228\\
 4&0.9235841&7&0.9422637&10&0.9555488
\end{array}
\]
\end{theorem}

Section~\ref{tests} reduces the proof to inequalities for finite matrices and a function of one real variable. The appendix describes their verification. A test on two intervals also shows that for a single nonnegative multiplier satisfying our section inequality the planar coefficient $1/(4b)$ is strictly below $2500/2507=0.9972078\ldots$ (Proposition~\ref{barrier}).

For a second application of the phase count we use the geometry of the domain. In a rectangle with rectangular holes we can follow the same sine coefficients from one end of the rectangle to the other. The gain over the Weyl term for the full rectangle then compensates for the cost of crossing the holes, provided their total width is small enough.

\begin{theorem}\label{holes}
Remove finitely many pairwise disjoint closed rectangles of widths $w_j$ and heights $h_j$ from the interior of $(0,L)\times(0,H)$, with all sides parallel to the axes. For $x>\pi$ put $d(x)=\max\{1/3,1/2-\sqrt{2\pi/x}/6\}$. For $tH>\pi$ the count $N_\Omega(E)=\#\{k:\lambda_k\le E\}$ satisfies
\[
 \pi N_\Omega(t^2)\le\frac{t^2|\Omega|}{4}
 -tL\,d(tH)+t\sum_j w_j\min\{13.2,t h_j/4\}.
\]
Consequently $\lambda_k>4\pi k/|\Omega|$ for every $k$ if $\sum_j w_j\le L/30$. The axes may be interchanged.
\end{theorem}

For square holes Jiang and Lin \cite[Theorem 1.15]{jl} prove Pólya's inequality under the less restrictive condition $2\sqrt{2}\pi\sum_j w_j\le L$. For stability under rescaling a fixed hole see also \cite[Remark following Theorem 1.1]{hjlw}. Liu and Zhang \cite[Theorem 1.3]{lz} treat thin rectangular frames. In Theorem~\ref{holes} the holes can extend nearly the full height of the rectangle, independently of their separation. The proof in Section~\ref{geometry} uses only the counting lemma and estimates on sine series.

\section{Counting by unitary evolution}\label{counting}

For the relation between eigenvalue counts and matrix Prüfer phases see Schulz-Baldes and Urban \cite[Theorem 5.1 and Corollary 5.2]{su}. Here the reciprocal weights in the two terms of the form lead to a direct trace estimate.

\begin{lemma}\label{phase}
Let $G(x)$ be a bounded measurable real symmetric matrix on a finite interval $I$, with $G\ge\epsilon I_r$ for some $\epsilon>0$. On $H^1_0(I;\mathbb R^r)$ the maximal dimension of a subspace on which
\[
 \int_I \big(W'{}^T G^{-1}W'-W^T G W\big)\,dx
\]
is nonpositive is at most $\pi^{-1}\int_I\operatorname{tr}G\,dx$.
\end{lemma}

\begin{proof}
Multiply the potential term by $s^2$. By compactness of the embedding into $L^2$, the dimension in question counts the positive parameters $s\le1$ giving a zero mode, with multiplicity. Indeed these are the inverse square roots of the eigenvalues of the mass form relative to the kinetic form. Write $Z=s^{-1}G^{-1}W'$. The weak equation gives
\[
 W'=sGZ,\qquad Z'=-sGW.
\]
Thus $Z+iW$ evolves by $U'=isGU$, starting at the identity matrix at the left endpoint. Denote the terminal value by $U_s$. A real initial vector $v$ gives zero terminal $W$ precisely when $U_sv=\overline{U_s}v$, or $U_s^T U_s v=v$. The complex kernel of this last equation is invariant under conjugation, so its complex dimension is the required real multiplicity.

The matrix $U_s$ is unitary and analytic in $s$ by the iterated integral series. Differentiating the evolution yields
\[
 -i U_s^*\partial_s U_s=\int_I U(x)^*G(x)U(x)\,dx>0.
\]
The same positivity holds for the transpose, since $-i\overline{U_s}\partial_s U_s^T=(-i(\partial_s U_s)U_s^*)^T$, and for $U_s^T U_s$ by the product rule. Consequently all eigenangles of $U_s^TU_s$ increase from zero. Indeed, locally in $s$ we may cut the circle off the spectrum and write $U_s^TU_s=e^{iA(s)}$ with $A$ analytic and Hermitian. By Rellich's theorem we may choose local analytic eigenangles and orthonormal eigenvectors. Differentiating the eigenvalue equation and projecting onto a multiple eigenspace gives the angle derivatives as the eigenvalues of the compressed generator. They are strictly positive. Each full turn therefore counts one return to the eigenvalue one, including a crossing at $s=1$. The sum of the lifted angles at one is $2\int_I\operatorname{tr}G\,dx$ by the determinant formula. Discarding the fractional turns proves the bound.
\end{proof}

We will apply the lemma to paths $W$ depending linearly on a Dirichlet spectral subspace. If a positive semidefinite matrix $G$ satisfies
\[
 |v^T W'|^2\le (v^T Gv)\,a(x)
\]
for all $v$, then $W'{}^T(G+\epsilon I_r)^{-1}W'\le a(x)$ by duality. Thus if $\int_I a\le\int_I W^T G W$ and the map to paths is injective, the same count holds by adding $\epsilon I_r$ and passing to the limit.

\section{A transverse multiplier inequality}\label{mult}

Put $n=d-1$ and write points as $(x,y)\in\mathbb R\times\mathbb R^n$. We use $\widehat v(q)=\int e^{-iq\cdot y}v(y)\,dy$. All Dirichlet functions are extended by zero.

\begin{proposition}\label{reduction}
Let $m$ be even, nonnegative, bounded and integrable on $\mathbb R^n$, let $B$ be the Fourier multiplier with symbol $m$, and put $b=(2\pi)^{-n}\int m$. Suppose that for every bounded open $S\subset\mathbb R^n$,
\begin{equation}\label{section}
 Q(v):=\|v\|_2^2-\|\nabla v\|_2^2\le\|1_S Bv\|_2^2
 \qquad(v\in H^1_0(S)).
\end{equation}
Then $\pi N_\Omega(E)\le b|\Omega|E^{d/2}$ for every $E>0$.
\end{proposition}

\begin{proof}
First suppose $\Omega\subset I\times Y$ for a bounded interval $I$ and a bounded box $Y$. Dilation reduces the energy to one. For $u$ in the real spectral subspace through one, integration of \eqref{section} over the sections $S_x=\{y:(x,y)\in\Omega\}$ gives
\[
 \|\partial_x u\|_2^2\le\int_I Q(u(x,\cdot))\,dx\le\|1_\Omega Bu\|_2^2.
\]
Indeed a subsequence of compactly supported smooth approximants converges in transverse $H^1$ for almost every $x$. Also $\|u\|_2\le |I|\|\partial_x u\|_2$.

Approximate the kernel of $B$ uniformly on $Y-Y$ by
$\sum_j a_j\cos(q_j\cdot(y-y'))$ with $a_j>0$ and $\sum_j a_j=b$. Truncate the measure $m(q)\,dq/(2\pi)^n$, put the omitted mass at zero and partition the remaining compact set finely. Let $F(y)$ have the pairs of entries $\sqrt{a_j}(\cos(q_j\cdot y),\sin(q_j\cdot y))$. The approximating kernel is $F(y)^TF(y')$. Set
\[
 W(x)=\int_Y F(y)u(x,y)\,dy,\qquad
 G(x)=\int_{S_x} F(y)F(y)^T\,dy.
\]
In particular $W\in H^1_0(I;\mathbb R^r)$, where $r$ is the length of $F$. The derivative $\partial_x u$ vanishes almost everywhere off $\Omega$ by zero extension. Cauchy--Schwarz gives
\[
 |v^T W'|^2\le(v^T Gv)\|\partial_x u(x,\cdot)\|_2^2.
\]
The restricted output of the approximation is $F(y)^T W(x)$ on $\Omega$. A uniform kernel error below $\eta/(|I||Y|)$ therefore gives
\[
 \int_I W^T G W\,dx\ge(1-\eta)^2\|\partial_x u\|_2^2
 \quad(0<\eta<1).
\]
In particular $W$ determines $u$ on the spectral subspace. Apply Lemma~\ref{phase} with $G/(1-\eta)$, multiplying the derivative bound on the right by $1-\eta$ to compensate. Indeed both the kinetic upper bound and the potential lower bound are then $(1-\eta)\|\partial_x u\|_2^2$. Since $\operatorname{tr}G=b|S_x|$, letting $\eta$ decrease to zero proves the assertion.

On an open set of finite volume the Dirichlet embedding into $L^2$ is compact by local compactness and Hölder's inequality on the tails, using a Sobolev bound in some $L^p$ with $p>2$. Exhaust by intersections with balls. Each eigenvalue decreases to the corresponding eigenvalue of $\Omega$ by the min--max principle and density of compactly supported smooth functions. Passing to the limit in $\lambda_k\ge(\pi k/(b|\Omega|))^{2/d}$ includes the closed endpoint.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{analytic}]
For $a>0$ take
\[
 m(q)=\frac{(1+a^2-|q|^2)_+}{2a}.
\]
Parseval's identity and the support of $v$ give
\[
 Q(v)+a^2\|v\|_2^2\le 2a\langle v,Bv\rangle
 \le a^2\|v\|_2^2+\|1_S Bv\|_2^2.
\]
Thus \eqref{section} holds. Radial integration gives
\[
 b=\frac{\omega_{d-1}(1+a^2)^{(d+1)/2}}{(2\pi)^{d-1}(d+1)a}.
\]
This is least at $a=1/\sqrt d$. Substitution in Proposition~\ref{reduction} gives the stated coefficient.
\end{proof}

\section{Testing several points of a section}\label{tests}

The Cauchy--Schwarz step in the preceding proof pairs $v$ and $Bv$ at the same point. At two different points we have more choices. For instance, if one lies outside $S$, both $v$ and its first derivatives vanish there almost everywhere, whereas $Bv$ need not vanish. We seek a single quadratic form that exploits these zero entries for every possible arrangement of the points relative to $S$.

Fix a unit vector $e$, a spacing $s>0$ and $N$ points $y+jse$, $0\le j<N$. At each take the triple
\[
 z_j=(v,\partial_e v,Bv)(y+jse).
\]
At points outside $S$ the first two entries vanish almost everywhere. The last entry is unrestricted.

Let $K$ be a real symmetric $3N$ by $3N$ matrix. For every subset $D$ of the indices require
\begin{equation}\label{mask}
 z^*Kz\le\sum_{j\in D}|z_{j,2}|^2
 \quad\text{if }z_{j,0}=z_{j,1}=0\text{ for }j\notin D.
\end{equation}
We number the entries from zero. Choosing $D$ to consist of the points in $S$, integrating in $y$ and dividing by $N$ bounds the integrated left side divided by $N$ by $\|1_S Bv\|_2^2$.

It remains to bound the same integrated form from below by $Q(v)$. Translations and derivatives become scalar multipliers under the Fourier transform, so this second comparison can be made frequency by frequency.

Take a radial symbol $m(r)$, $r=|q|$, and average over uniform $e$. Write $w$ for the first coordinate of a uniform point of the unit sphere in $\mathbb R^n$, using both signs when $n=1$. By Parseval the sufficient frequency test for \eqref{section} is
\begin{equation}\label{freq}
 P(r)=r^2-1+N^{-1}\mathbb E[Z^*KZ]\ge0,\quad
 Z_j=e^{ijsrw}(1,irw,m(r)),\quad r\ge0.
\end{equation}
In fact the integral of $P(|q|)|\widehat v(q)|^2$ against $dq/(2\pi)^n$ is the difference between the averaged quadratic form and $Q(v)$.

\begin{proof}[Proof of Theorem~\ref{finite}]
The appendix verifies \eqref{mask} and \eqref{freq} for $N=12$ in the plane and $N=6$ otherwise. With $A=n\int_0^\infty m(r)r^{n-1}\,dr$ we have $b=\omega_n A/(2\pi)^n$. Thus the last check,
\[
 C_d^d\le\left(\frac{\omega_d}{2\omega_n A}\right)^2,
\]
gives the result by Proposition~\ref{reduction}.
\end{proof}

\subsection{An obstruction on two intervals}

In dimension two equality in the desired counting constant would require $b=1/4$. The following restriction concerns \eqref{section} with one multiplier for all sections.

\begin{proposition}\label{barrier}
For $n=1$ every multiplier in Proposition~\ref{reduction} has $b>1/4+7/10000$.
\end{proposition}

\begin{proof}
Drop the restriction of the output in \eqref{section} and test on $(-R,R)$ with $e^{i\xi y}\phi(y/R)$ for a fixed nonzero $\phi\in C_c^\infty(-1,1)$. Complex tests follow by adding the real and imaginary inequalities. After division by the squared norm, Parseval and the approximate identity with density proportional to $R|\widehat\phi(R(q-\xi))|^2$ give $1-\xi^2\le m(\xi)^2$ at Lebesgue points of $m^2$. Thus $m\ge(1-q^2)_+^{1/2}$ almost everywhere. The excess changes the kernel by at most $\delta=b-1/4$ uniformly.

Take $L=57/10$, $h=23/20$ and the interval $(h/2,h/2+L)$ together with its reflection. On the right interval set $u=(y-h/2)/L$, $z=2u-1$ and
\[
 v(y)=p(u)=4u(1-u)(100-16z-71z^2+11z^3+15z^4).
\]
Extend evenly. This is a nonnegative Dirichlet test. The semicircle kernel, by termwise integration of the exponential, is
\[
 \sum_{j\ge0}\frac{(-1)^j y^{2j}}{4^{j+1}j!(j+1)!}.
\]
Let $K_{23}$ be the sum through $j=23$ and $\eta$ the absolute value of term 24 at $2L+h$. Alternating decrease from that term bounds the remainder by $\eta$ on the range of differences. Put
\[
 g(u)=L\int_0^1 [K_{23}(L(u-t))+K_{23}(h+L(u+t))]p(t)\,dt .
\]
By symmetry and the triangle inequality, \eqref{section} implies
\[
 \sqrt{Q(v)/(2L)}\le \|g\|_{L^2(0,1)}+(\eta+\delta)\|v\|_1 .
\]
For $\delta=7/10000$ the reverse strict inequality holds. The supplementary calculation integrates the polynomials by $\int_0^1u^j\,du=1/(j+1)$. With $a=Q(v)/(2L)$, $c=\int_0^1g^2$ and $b_0=(\eta+7/10000)\|v\|_1$, it checks $a-c-b_0^2>0$ and $(a-c-b_0^2)^2>4b_0^2 c$.
\end{proof}

\section{Rectangles with holes}\label{geometry}

A hole changes the transverse Dirichlet basis twice, once at each vertical side. To keep a single path in Lemma~\ref{phase}, we expand in the sines of the full rectangle throughout. The price is that the resulting count initially includes the area of the holes. We will recover this area up to an error proportional to their total width.

Scale the domain by $t$ and work at energy one, writing $L,H$ for the scaled dimensions. In each vertical strip between successive vertical sides let $S$ be the occupied part of $(0,H)$ and $F$ its complement, up to endpoints. Write $r$ for the number of gap intervals in $F$. We use the same normalized Dirichlet sines $\phi_i$ of $(0,H)$ in every strip. Put $p_i=i\pi/H$ and
\[
 b_i=\sqrt{1-p_i^2}\quad(p_i<1),\qquad
 k_i=\sqrt{p_i^2-1}\quad(p_i\ge1).
\]
Call these the low and high indices respectively. Put $B=\operatorname{diag}(b_i)$ on the low indices. For the sine coefficients $u_i$ of a zero-extended function on a section define
\[
 W_i=\sqrt{b_i}\,u_i\quad(p_i<1),\qquad z_i=k_i u_i\quad(p_i\ge1).
\]
Then $Q(u)=W^TBW-\|z\|^2$. The path $W$ is continuous across every cut since it always uses the same sines. Let
\[
 K=B^{1/2}1_S B^{1/2},
\]
where multiplication is compressed to the low modes. For functions on the domain, $|v^T W'|^2\le(v^TKv)\|\partial_x u(x,\cdot)\|^2$ as in Proposition~\ref{reduction}. Thus $B$ bounds the potential term and $K$ controls the derivative. We could use $B$ for both, since $K\le B$, but its trace is independent of the gaps. The trace of $K$, on the other hand, integrates the diagonal of the sine kernel only over the occupied part of the section. We need a common bound close to $K$ in trace.

\begin{lemma}\label{gap}
There is a real symmetric $G\ge K$ such that
\[
 Q(u)\le W^TGW\quad(u\in H^1_0(S)),\qquad
 \operatorname{tr}(G-K)\le 11.34r.
\]
\end{lemma}

To see where the saving comes from, write the part of $Q(u)$ still to be estimated as
\[
 Q(u)-W^TKW=W^T(B-K)W-\|z\|^2.
\]
The first term is the integral over the gaps of the square of $\sum_{p_i<1} b_i u_i\phi_i$. Since $u$ vanishes there, the high modes must cancel the low modes. We use this cancellation to bound the first term by $\|z\|^2$ plus a quadratic form in $W$ of small trace. The remaining cost comes from the endpoints of the gaps and from frequencies near one.

\subsection{Cancellation on the gaps}
We test the vanishing of $u$ against the sine modes of each gap. Let $\psi_j$ run over the normalized Dirichlet sines of all gaps, extended by zero. On a gap of length $g$ their frequencies are $q_j=j\pi/g$, with the gap understood in the index. The overlap matrix $U_{ij}=\langle\phi_i,\psi_j\rangle$ is an isometry on the gap coefficients. Define
\[
 A_{ij}=\sqrt{b_i}U_{ij}\quad(p_i<1,\ \text{all }j).
\]
Thus $AA^T=B-K$. In particular the positive term above is $\|A^TW\|^2$. For the cancellation identity we need a second matrix on the low gap frequencies. For $q_j<1$ let $c_j=\sqrt{1-q_j^2}$ and set
\[
 V_{ij}=b_i^{3/2}U_{ij}/c_j\quad(p_i<1),\qquad
 X_{ij}=k_i U_{ij}/c_j\quad(p_i\ge1).
\]
The columns of $X$ are square summable since $\psi_j\in H^1_0(0,H)$. Testing against $\psi_j$ gives
\begin{equation}\label{cancel}
 V^T W=X^T z.
\end{equation}
Indeed $\int(u'\psi_j'-u\psi_j)=0$ since $u$ vanishes on the gap, and expansion in the box sines gives the identity. We will use the high-mode energy $\|z\|^2$ to pay for $\|A^TW\|^2$ one singular direction of $X$ at a time.

\subsection{Estimates near the threshold}

We first set aside the frequencies closest to one. For the estimates alone omit the last low and the first high index of the box and do the same in each gap, whenever present. We will account for these rows and columns by rank in the proof of Lemma~\ref{gap}. A subscript $0$ denotes the remaining low rows and low columns for $A,U,V$, and the remaining high rows and low columns for $X$. Write $C=\operatorname{diag}(c_j)$ on the remaining low columns. Let $A_1$ have the remaining low rows and remaining high columns. We claim, with the Hilbert--Schmidt norm,
\begin{equation}\label{est}
\begin{aligned}
 A_0-V_0&=J+Y,\qquad \operatorname{rank}J\le2r,\qquad
 \|Y\|_{\mathrm{HS}}^2\le1.13r,\\
 \|A_0-U_0 C^{1/2}\|_{\mathrm{HS}}^2&\le r/3,\qquad
 \|X_0 C^{1/2}\|_{\mathrm{HS}}^2\le1.28r,\\
 \|A_1\|_{\mathrm{HS}}^2&\le1.28r .
\end{aligned}
\end{equation}

The first line isolates a term of rank at most two per gap. The next two estimates compare $A_0$ and $X_0$ through the common weight $C^{1/2}$. The last handles the high gap frequencies, for which we have no cancellation identity.

Fix one gap $(a,a+g)$. Integration by parts gives
\[
 (p_i^2-q_j^2)U_{ij}
 =\phi_i(a+g)\psi_j'(a+g)-\phi_i(a)\psi_j'(a)=D_{ij}.
\]
This matrix has rank at most two and $|D_{ij}|\le4q_j/\sqrt{Hg}$. On the low block abbreviate $b=b_i$, $c=c_j$. Then
\[
 (A_0-V_0)_{ij}=\frac{D_{ij}}{c\sqrt b}
                  -\frac{D_{ij}}{\sqrt b(b+c)}.
\]
Take these terms as $J$ and $Y$, respectively. Also
\[
 |(A_0-U_0 C^{1/2})_{ij}|
 =\frac{|D_{ij}|}{(b+c)(\sqrt b+\sqrt c)} .
\]
Both identities remain valid at equal frequencies.

We sum separately over even and odd $j$ in each gap. In fact
\[
 D_{ij}=\frac{2q_j}{\sqrt{Hg}}\big((-1)^j\sin(p_i(a+g))-\sin(p_i a)\big).
\]
For fixed $i$ the two squared parenthetical factors sum to at most four. The functions of $q$ multiplying them below are convex on the relevant side of one. Thus for each parity we can bound the sum by the integral divided by $2\pi/g$, using the disjoint intervals of radius $\pi/g$ centred at the retained $q_j$. Omitting the nearest frequency on either side keeps these intervals on that side. This gives a factor $8/\pi^2$ after summing in $p$ by rectangles of width $\pi/H$ towards one, using majorants increasing towards one after integration in $q$ (for $A_1$ we use $1/b$ below). Throughout, $b=\sqrt{1-p^2}$ and $c=\sqrt{1-q^2}$ for frequencies below one. Convexity on $0<q<1$ follows by taking products of nonnegative increasing convex functions, using the concavity of $c$.

For $Y$ the bound per gap is
\[
 \frac8{\pi^2}\int_0^1\frac{dp}{b}\int_0^1\frac{q^2\,dq}{(b+c)^2}
 \le\frac4\pi(2\log 2-1/2)<1.13.
\]
Indeed the inner integral is at most $\int_0^1 c\,dc/(b+c)^2=\log(1/b)+\log(1+b)-1/(1+b)$. The last two terms sum to at most $\log 2-1/2$, and the integral of $\log(1/b)$ against $dp/b$ is $(\pi/2)\log 2$ by the double-angle formula.

For $A_0-U_0 C^{1/2}$ the squared denominator is at least $16(bc)^{3/2}$. The bound per gap is therefore
\[
 \frac1{2\pi^2}\int_0^1\frac{dp}{b^{3/2}}\int_0^1\frac{q^2\,dq}{c^{3/2}}\le\frac13.
\]
The first integral is at most $\pi$ by $p=\sin\theta$ and $\cos\theta\ge1-2\theta/\pi$. The second is two thirds of the first by integration of the derivative of $q(1-q^2)^{1/4}$.

For $X_0 C^{1/2}$ use $(p^2-1)/(p^2-q^2)^2\le1/(p^2-q^2)$. The bound is
\[
 \frac8{\pi^2}\int_0^1\frac{q^2}{c}\int_1^\infty\frac{dp}{p^2-q^2}\,dq
 =\frac8{\pi^2}\int_0^1\frac{q\operatorname{arctanh}q}{c}\,dq
 =\frac4\pi<1.28
\]
by integration by parts. Finally for $A_1$, $q/(q^2-p^2)$ is the average of $(q-p)^{-1}$ and $(q+p)^{-1}$, so its square is convex for $q>1$. Integrating in $q$ first gives
\[
 b\int_1^\infty\frac{q^2\,dq}{(q^2-p^2)^2}
 =\frac1{2b}+\frac{b}{2p}\operatorname{arctanh}p\le\frac1b .
\]
This gives the same bound $4/\pi$ and proves \eqref{est}.

\subsection{Using the high modes}

\begin{proof}[Proof of Lemma~\ref{gap}]
For $r=0$ take $G=B$. Otherwise let $V_*,X_*$ retain all rows but only the low gap columns retained in $V_0,X_0$. For $\epsilon>0$ put
\[
 T=AA^T-V_*(X_*^TX_*+\epsilon I)^{-1}V_*^T,\qquad G=K+T_+ .
\]
Here $T_+$ denotes the positive part. By \eqref{cancel} the subtracted form on $W$ is at most $\|z\|^2$, so $G$ gives the required form bound.

We estimate $\operatorname{tr}T_+$ for small $\epsilon$. Since $T\le I$, compression to a subspace of codimension $m$ costs at most $m$ by interlacing. Omit the last low box row and compress to $\ker J^T$, at cost at most $1+2r$. Replacing $X_*$ by $X_0$ in the inverse changes the form by rank at most one, since only one row is removed. Compress to the kernel of this change at cost at most one more. On the resulting subspace $V_0^Tw=A_0^Tw-Y^Tw$.

The omitted gap columns of $A$ cost at most $2r$ in trace since $\|A\|\le1$, and the remaining high columns cost at most $1.28r$ by \eqref{est}. For the low columns use an orthonormal eigenbasis of $M=X_0^TX_0+\epsilon I$. In a direction with eigenvalue $s$, let $a,y$ be the coordinates of $A_0^Tw,Y^Tw$. Then
\[
 a^2-(a-y)^2/s\le y^2+\min(s,1)a^2.
\]
For $s\le1$ expand $a^2-y^2=2a(a-y)-(a-y)^2$ and use $2a(a-y)\le s a^2+(a-y)^2/s$. For $s>1$ drop the subtraction.

Thus with $P=\min(M,I)$ by spectral calculus, the low columns cost at most
$\|Y\|_{\mathrm{HS}}^2+\|A_0P^{1/2}\|_{\mathrm{HS}}^2$.
Indeed we have bounded the compressed form by a positive matrix, whose trace bounds the sum of the positive eigenvalues of the form. Since $P\le I$, $P\le M$ and $\|U_0\|\le1$,
\[
 \|A_0P^{1/2}\|_{\mathrm{HS}}
 \le\|A_0-U_0 C^{1/2}\|_{\mathrm{HS}}+\sqrt{\operatorname{tr}(CM)}
 \le\sqrt{r/3}+\sqrt{1.28r+\epsilon\operatorname{tr}C}.
\]
Adding the bounds gives
\[
 \limsup_{\epsilon\downarrow0}\frac{\operatorname{tr}T_+}{r}
 \le 6+1.28+1.13+\left(\sqrt{1/3}+\sqrt{1.28}\right)^2<11.34 .
\]
\end{proof}

\subsection{The trace on a section}

\begin{proof}[Proof of Theorem~\ref{holes}]
Suppose $H>\pi$. We first estimate the saving for the full rectangle, then subtract the contribution of each gap. Write $\operatorname{tr}B=H/4-d_0$. We use $d(H)\le d_0\le1$. The bound $d_0\ge1/3$ is due to Liu and Zhang \cite[Lemma 3.2]{lz}. For completeness, put $R=H/\pi$ and $f(x)=\sqrt{1-x^2/R^2}$. Right rectangles give the upper bound. Lower trapezoids up to $\lfloor R\rfloor$ and the remaining integral, at least $2s f(\lfloor R\rfloor)/3$ for $s=R-\lfloor R\rfloor$ by factoring $R^2-x^2$, give
\[
 d_0\ge 1/2-(1/2-2s/3)f(\lfloor R\rfloor)
 \ge1/2-\sqrt2/(6\sqrt R).
\]
For the last inequality maximize $(1/2-2s/3)\sqrt{2s}$ where positive. This suffices for $R\ge2$. For $1\le R\le2$ the convex function $\pi R/4-\sqrt{1-R^{-2}}$ has tangent at $1.27$ exceeding $0.37$ at both endpoints.

The diagonal kernel of $B$ is $H^{-1}\sum_i b_i(1-\cos(2\pi i y/H))$. Its constant term integrates over $S$ to $|S|/4-d_0|S|/H$. To bound the cosine terms on the gaps we use
\[
 \left|\sum_i b_i\sin(i\theta)/i\right|\le\pi+1 .
\]
By symmetry take $0<\theta\le\pi$. Bound each of the first $\lfloor\pi/\theta\rfloor$ terms by $\theta$. Abel summation on the remainder gives at most one since consecutive geometric sums have modulus at most $1/\sin(\theta/2)\le\pi/\theta$. Evaluating the primitive at the two ends of each gap costs at most $(\pi+1)/\pi$ per gap. Since $d_0|S|/H\ge d(H)(1-r)$ and $d(H)\le1/2$, Lemma~\ref{gap} gives
\[
 \operatorname{tr}G\le |S|/4-d(H)+(11.34+1+1/\pi+1/2)r
 \le |S|/4-d(H)+13.2r .
\]
The spectral subspace through one satisfies $\int\|\partial_xu\|^2\,dx\le\int Q(u)\,dx$ with section norms. Hence $W=0$ along the path forces $\partial_x u=0$ and $u=0$. Lemma~\ref{phase} now gives $\pi N_\Omega(1)\le|\Omega|/4-Ld(H)+13.2\sum_j w_j$ in scaled units, since $\int r\,dx=\sum_j w_j$.

Filling a hole replaces its cost by $w_jh_j/4$ by domain monotonicity. Choose the smaller cost for each hole and undo the dilation. For $x=tH>\pi$ we have $\min\{13.2,x/4\}<30d(x)$, using $d(x)\ge1/3$ for $x<40$, $d(x)>0.43$ for $40\le x<50$ and $d(x)>0.44$ for $x\ge50$. This proves strictness under the width condition. For $tH\le\pi$ even the enclosing rectangle has no eigenvalue through $t^2$.
\end{proof}

\appendix
\section{Verification of the multiplier bounds}

Run \suppfile{transverse/verify.py}{\texttt{python3 verify.py}} with assertions enabled in the extracted \suppfile{transverse-dirichlet-bounds-proof.zip}{verification archive} or in the \texttt{anc/} directory of the source archive. The only other files needed are the \suppfile{transverse/matrices.json}{nine matrices} and the \suppfile{transverse/obstruction.py}{two-interval calculation}. The checks use integer and rational arithmetic. The displayed decimal slopes are diagnostic only.

\subsection{Data and quadratic forms}

Each record gives $n$, the spacing $s$ as the field \texttt{s} divided by $100$ and by \texttt{den} (default one), and $10^9 K$. For each of the $2^N$ choices in \eqref{mask}, delete the forced zero coordinates from the difference of the right and left matrices. The verifier checks positive definiteness by fraction-free elimination. At a pivot $p$ it replaces a trailing entry $a_{ij}$ by $(pa_{ij}-a_{ki}a_{kj})/p_{\mathrm{prev}}$, with initial divisor one. The bordered minor identity gives the leading principal minors as successive pivots.

Write $K_{ij}$ for the three by three blocks. For $0\le l<N$ set
\[
 H=\frac{2-1_{\{l=0\}}}{N}\sum_{i=0}^{N-l-1} K_{i,i+l}.
\]
Use the six coefficients
\[
 (x,y,z,a,b,c)=(H_{00},H_{11},H_{10}-H_{01},
 H_{02}+H_{20},H_{12}-H_{21},H_{22}).
\]
With $t=lsr$ the contribution to \eqref{freq} at lag $l$ is
\[
 (x+am+cm^2)\mathbb E\cos(tw)
 +yr^2\mathbb E[w^2\cos(tw)]
 +(z+bm)r\mathbb E[w\sin(tw)] .
\]
In particular the signs of both sine terms follow from conjugating the derivative in the first factor.

\subsection{Angular integrals}

Start with $T_0=1$ and put $T_{j+1}=-t^2T_j/((2j+2)(2j+n))$. The even moment ratio of $w$ is $(2j+1)/(2j+n)$ by the beta integral, also valid for $n=1$. The three expectations above have respective series terms
\[
 T_j,\qquad \frac{2j+1}{2j+n}T_j,\qquad \frac{t}{2j+n}T_j .
\]
For $p=\lceil t\rceil\le6600$ use $F=3p+48$ terms. Taylor's inequality through degree $2F-1$ gives error at most $t^{2F}/(2F)!\le(e/6)^{2F}<10^{-30}$.

At scale $D=10^{\lfloor p/2\rfloor+45}$ each fixed-point division introduces error at most $1/D$. A recurrence error propagates over $k$ further steps by a factor at most $t^{2k}/(2k)!$. Thus the total error before final conversion is bounded by $F((p+1)e^p+1)/D<10^{-34}$, using $e<\sqrt{10}$ and $p\le6600$. At scale $10^{22}$ the error per expectation is below two units. Since $N\le12$, the six coefficients have modulus at most $400$ and $0\le m\le2$, subtracting $10^7(1+r^2)$ units covers all these errors.

\subsection{Interpolation and the tail}

The symbol is linear between nodes $i/8000$ up to $1.36$, then zero. Node heights are multiples of $10^{-8}$ chosen by bisection where necessary. The verifier checks the inequalities at the chosen heights, the zero endpoint and the bounds $|m|\le M=2$, $|m'|\le L=6$. For the six amplitudes the following rows bound the absolute derivatives of orders zero through two divided by $1+r^2$ on each segment.
\[
\begin{array}{c|rrrrrr}
 &1&r^2&r&m&rm&m^2\\ \hline
 0&1&1&1&M&M&M^2\\
 1&0&2&1&L&L+M&2ML\\
 2&0&2&0&0&2L&2L^2
\end{array}
\]
Angular derivatives of order $j$ cost at most $(ls)^j$. The product rule thus gives a bound $|P''(r)|\le J(1+r^2)$ on each segment. On $[u,v]$ the check requires slack at both ends of at least $J(1+v^2)(v-u)^2/8$, the linear interpolation error. Between $1.36$ and the integer cutoff $Q$ the same test uses $M=L=0$ and recursive subdivision.

For $r\ge Q$ only the coefficients $x,y,z$ remain. In dimension $n=1$ the quadratic oscillation is $\sum_l y_l T_l(\cos(sr))$, now with Chebyshev polynomials $T_l$. The minimum over a mesh of width $10^{-4}$ in $[-1,1]$ is reduced by $\sum_l l^2|y_l|/20000$ using $\|T_l'\|_\infty\le l^2$. For $n>1$ bound $|\mathbb E[w^2\cos(tw)]|$ by $1/n$ or the following smaller bounds when available.

For $n=2$ the arcsine mass outside $[-0.98,0.98]$ is below $0.14$ since $\cos(0.07\pi)<0.98$. On that interval $w^2/(\pi\sqrt{1-w^2})$, extended by zero, has total variation $4(0.98)^2/(\pi\sqrt{1-0.98^2})<7$. Integration by parts gives $0.14+7/t$. For $3\le n\le9$ the density is $c_n(1-w^2)^{(n-3)/2}$ with $c_n\le4$ by normalization. After multiplication by $w^2$ there is one peak on each half, so the variation including endpoint jumps is at most $16$, giving $16/t$.

After division by $r^2$ the bounds on the remaining losses $(1+\sum_l |x_l|)/r^2+\sum_l|z_l|/r$ decrease. Thus a check at $Q$ suffices. Finally the program integrates the affine pieces against $nr^{n-1}$ exactly and uses $\omega_d/\omega_{d-1}=\frac{d-1}{d}\,\omega_{d-2}/\omega_{d-3}$ for $d\ge3$, starting with $2$ in dimension one and $\pi/2$ in dimension two. Machin's formula and alternating series give the lower bound for $\pi$.

\end{document}